\documentclass[11pt,letterpaper]{article}
\usepackage{lmodern}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
pdftitle={Korevaar's conjecture on the two-dimensional M\"untz--Sz\'asz problem for lattice points},
pdfauthor={Christopher D. Long}}
\newcommand{\N}{\mathbb N}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\HH}{\mathbb H}

\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\title{Korevaar's conjecture on the two-dimensional\\
M\"untz--Sz\'asz problem for lattice points}
\author{Christopher D. Long}
\date{24 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
Let $E$ be a set of positive integer pairs in a fixed closed angular sector away from both axes in the first quadrant. We prove that if a nonzero bounded holomorphic function on the product of two right half-planes vanishes on $E$, then $\sum_{(m,n)\in E}1/(mn)<\infty$. Consequently, divergence suffices for completeness of the corresponding monomials in $L^2$ of the unit square and for uniform density among continuous functions vanishing on the coordinate axes. This proves the sufficiency assertion in Hayman and Lingham's Problem 7.19. We use truncated multiplication to place local groups of zeros on algebraic curves. A stopping argument for concave functions controls the nonlinear components and the short line segments. The remaining lines are counted simultaneously by the zeros of one-variable restrictions.
\end{abstract}
\section{The lattice problem}
For a set $E\subset\N^2$ of distinct pairs of positive integers, consider the span of $x^m y^n$, $(m,n)\in E$, on the unit square. In Problem 7.19 of Hayman and Lingham \cite{HL}, J.~Korevaar asks whether divergence of the reciprocal product sum suffices for density when the exponents lie in an angle bounded away from the axes. We prove a zero-set estimate that implies both density assertions in that problem.

Write $\HH=\{z\in\mathbb C:\Rea z>0\}$. The notation $I\Subset(0,\infty)$ below denotes a compact interval of positive slopes.

\begin{theorem}\label{result}

Let $0\ne F\in H^\infty(\HH^2)$. For $R=2^j$, $j\ge1$, let $E_j$ be any set of lattice zeros $(m,n)$ of $F$ with $R\le m<2R$ and $n/m\in I$. Then
\[
 \sum_{j\ge1}d_j<\infty,\qquad d_j=\frac{\# E_j}{2^{2j}}.
\]
\end{theorem}
\begin{corollary}\label{density}
Let $E$ consist of distinct positive integer pairs with $\varepsilon m\le n\le m/\varepsilon$, $0<\varepsilon\le1$. If $\sum_{(m,n)\in E}1/(mn)=\infty$, the span of $x^my^n$ is dense in $L^2([0,1]^2)$ and uniformly dense in the continuous functions vanishing on the coordinate axes.
\end{corollary}
\begin{proof}
On the given sector $mn\asymp R^2$ in each dyadic block. The omitted row $m=1$ contributes finitely many terms. If uniform density fails, Hahn--Banach and the Riesz representation theorem give a finite measure $\mu$ annihilating the monomials, with nonzero restriction to $(0,1]^2$. An $L^2$ annihilator likewise gives a finite measure by Cauchy--Schwarz, with no mass on the axes. In either case
\[
 F(z,w)=\int_{(0,1]^2} x^z y^w\,d\mu(x,y)
\]
is bounded and holomorphic on $\HH^2$ and vanishes on $E$. Its values at $(1+is,1+it)$ are, up to convention, the Fourier transform of the image of $xy\,d\mu$ under $(\log x,\log y)$. This measure is nonzero by restriction to the increasing squares $[1/k,1]^2$. Fourier uniqueness gives $F\not\equiv0$, contradicting Theorem~\ref{result}.
\end{proof}

\subsection{Relation to previous results}
The positive upper density theorem of Korevaar and Hellerstein \cite{KH}, extended by Ronkin \cite{Ro}, implies uniqueness if the number of points in balls of radius $T$ divided by $T^2$ has positive upper limit. See Berndtsson \cite[Theorem 5.2]{Be} and the discussion in \cite{Be2}. For other approaches to completeness and uniqueness, see Bloom \cite{Bl} on Kergin interpolation and Vidras \cite{Vi} on local residues.

Kro\'o \cite{Kr} attributes the conjectural planar counting condition to Korevaar \cite{Ko}. In our setting, writing $A(T)=\#\{(m,n)\in E:m+n\le T\}$ gives by Tonelli
\[
 \int_1^\infty A(T)\,\frac{dT}{T^3}
 =\frac12\sum_{(m,n)\in E}(m+n)^{-2}
 \asymp_I \sum_{(m,n)\in E}\frac1{mn}.
\]
Kro\'o \cite{Kr} proves density on compact subsets of the open positive orthant for sets satisfying a recursive geometric condition. In the plane, infinitely many distinct affine lines must each carry a one-dimensional M\"untz subset of the exponent set \cite{Kr}. He also constructs such sets with counting function majorized by any positive, continuous, increasing $\mu$ satisfying $\int_1^\infty \mu(t)t^{-2}\,dt=\infty$.

Here is a distinction between these hypotheses. For each sufficiently large $j$, take the integer pairs
\[
 2^j\le m<2^{j+1},\qquad \frac{m}{2j}\le n-m\le\frac{m}{j}.
\]
There are $\asymp 4^j/j$ pairs in this block. Thus the reciprocal product sum diverges and the upper planar density is zero. Yet every affine line meets the union in only finitely many points. Indeed, along any unbounded subsequence $n/m\to1$ and $n-m\to\infty$. A vertical line contains only finitely many of the points. For any other line the first limit forces its slope to be one and the second rules out that slope.

The failure of necessity is recorded in \cite[arXiv, Problem~7.19]{HL} in connection with Hellerstein \cite{He}. For clarity, a direct lattice example is
\[
 E=\{(k\ell,(k+1)\ell):k,\ell\ge1\}.
\]
Its reciprocal sum is finite. A bounded holomorphic function vanishing there vanishes on every slice $(kz,(k+1)z)$ by the half-plane Blaschke condition. For fixed $w\in\HH$, the zeros $(w,(1+1/k)w)$ then force vanishing by the identity theorem in the second variable. Thus the same duality argument gives both density conclusions.

\subsection{Outline of the proof}
Normalize $\|F\|_\infty\le1$. There are two distinct summations. The first concerns the variation with radius of concave majorants of directional averages of $-\log|F|$. It controls the local degrees of auxiliary polynomials and the cost of discarding short groups. The second concerns actual zeros of $z\mapsto F(z,tz)$. It is independent of the original block in which an auxiliary polynomial was constructed.

The analytic estimates in Section~\ref{sec:anchors} supply all the local normalizations. Sections~\ref{sec:jet} and~\ref{sec:curve} supply the two interpolation estimates. Sections~\ref{sec:energy} and~\ref{sec:cells} use angular subdivision to reduce the count to lines with many points. In Section~\ref{sec:lines} each of these lines produces a set of slopes on which the radial restriction is small. Section~\ref{sec:pay} compares all the lines meeting a given ray with the zeros of that restriction.

All dyadic scales are powers of two. In the estimates $A\ll B$ means $A\le CB$ for a constant $C$. Constants may depend on $F$ and on fixed slope margins. They are independent of the large dyadic parameter $X$ and the block $R\ge X^{400}$. Use
\[
 L=\log X,\qquad r=RX^{-150},\qquad Y=RX^{150}.
\]
We first keep $X$ fixed and vary $j$. We later assign a single $X$ to each sufficiently large $j$. The assumption $R\ge X^{400}$ gives a lower bound only. In particular we cannot absorb a factor of $\log R$ into a fixed power of $X$.
\section{Radial and angular normalization}\label{sec:anchors}
Write $u=-\log|F|$, allowing $+\infty$. All shifts $\tau$ are real. Fix compact positive intervals $I\Subset J'\Subset J\Subset I_0$, each inclusion having a positive margin. On $I_0$ define
\[
 T_s(t,\tau)=\frac2{\pi s}\int_{-\pi/2}^{\pi/2}
 u(se^{i\theta},tse^{i\theta}+i\tau)\cos\theta\,d\theta ,
\quad
 g_s=\operatorname{conc}\left(t\mapsto\inf_{|\tau|\le s}T_s(t,\tau)\right),
\]
where $\operatorname{conc}$ is the least concave majorant on $I_0$. Write $g=g_Y$ and $\Delta=g_r-g_Y$.

\paragraph{Half-disc comparison.} For a nonnegative superharmonic function defined on the right half-plane the harmonic extension of the arc data with zero diameter data is a minorant, by approximation from below. The reflected disc Poisson kernel at $\zeta=z/s$ is
\[
 \frac{2}{\pi}\frac{(1-|\zeta|^2)\Rea\zeta\cos\theta}
 {|e^{i\theta}-\zeta|^2|e^{i\theta}+\bar\zeta|^2}.
\]
Indeed take continuous arc minorants supported away from the endpoints, extend by odd reflection and pass up to the arc data. For any smaller radius $s'$ the first cosine mode of the harmonic extension scales by $s'/s$ by orthogonality on the semicircle. After division by $s'$ this gives $T_{s'}\ge T_s$ at fixed shift. The kernel expansion near zero gives
\[
 u(z,tz+i\tau)\ge (1-O(|z|/s))(\Rea z)T_s(t,\tau)
\]
for $|z|/s$ small. The statements include identically vanishing slices by convention. Fix $x_0>0$ with $F(x_0,\cdot)\not\equiv0$. The continuous maximum of $|F(x_0,tx_0+i\tau)|$ over $|\tau|\le1$ has positive minimum on the slope interval. This bounds the infima and hence $g_s$ uniformly for large $s$. As $s$ increases, the allowed shifts form nested increasing sets, and each fixed-shift average decreases. Consequently the $g_s$ decrease, are nonnegative, and have uniformly bounded Lipschitz constants and curvature masses on interior intervals. In particular
\[
 \sum_{j:R\ge X^{400}}\int_J\Delta(t)\,dt\ll L
\]
by the overlap of the intervals $[\log r,\log Y]$ in a decreasing function. We call a block good if $\int_J\Delta\le X^{-1}$. At most $O(XL)$ eligible blocks fail.

Uniformly for $|z|\le 10R$, $z\in\HH$, $|\tau|\le 10R$ and slopes in $J$ we have
\begin{equation}\label{base}
 u(z,tz+i\tau)\ge (g(t)-\varepsilon_X)\Rea z,\qquad \varepsilon_X=C X^{-120}.
\end{equation}
Indeed the kernel estimate at $Y$ gives this for the infimum before concavification even for $|\tau|\le Y$. Fix $z$ and use rectangles in $w$ with vertical sides $\Rea w=t_i\Rea z$ at two slopes in $I_0$ and horizontal sides $\im w=\pm Y/2$. The affine interpolation of the two endpoint lower bounds loses at most $C\Rea z\exp(-cY/\Rea z)$ in the central half in height, by harmonic measure. For width $b$ and horizontal midpoint $a$ use the barrier $\cos((\Rea w-a)/b)\cosh(\im w/b)/(\cos(1/2)\cosh(Y/(2b)))$. On the vertical sides $|\im w-t_i\im z|\le Y/2+O_{I_0}(R)<Y$ and the target lies in the central half. Taking the supremum of all chords gives \eqref{base}. In this last step the supremum of chords equals the least concave majorant. To see this, maximize the ordinate over finite convex combinations with a prescribed abscissa. On each finite support a maximizing extreme point has at most two nonzero weights.

\paragraph{Anchors.}
For $RX^{-26}\le S\le R$, $1\le x\le2$, $t\in J$, there is $|\tau|\le r$ and a point $z_*$ on $|z|=xS$ within $\epsilon S$ of $xS$ with
\begin{equation}\label{anchor}
 u(z_*,tz_*+i\tau)-(g(t)-\varepsilon_X)\Rea z_*\ll_\epsilon S(\Delta(t)+\varepsilon_X).
\end{equation}
Choose a shift whose average at $r$ is within $\varepsilon_X$ of the infimum, use monotonicity at $xS$, and integrate the nonnegative excess on the indicated subarc. The full cosine integral of the excess, multiplied by $2/(\pi xS)$, is at most $\Delta(t)+2\varepsilon_X$ since the normalized integral of $\Rea z$ is one. Here $\epsilon$ is an arbitrarily small fixed constant.

In a good block we also need unshifted anchors at $x=3/2$. For each $S$ as above, on $J'$ there is a measurable $M_S(t)\ge0$ with
\begin{equation}\label{real}
 \int_{J'}M_S\ll X^{-1},\qquad
 u(z_*,tz_*)-(g(t)-\varepsilon_X)\Rea z_*\le S M_S(t),\quad
 |z_*-1.5S|\le .01 S .
\end{equation}
The point can depend on $t$. The notation $M_S$ suppresses dependence on $R$ and $X$. Partition into intervals of lengths comparable to $b=X^{-40}$, choosing $t_0$ in each with $\Delta(t_0)$ at most twice its average (or arbitrarily close, within $\varepsilon_X$). Use \eqref{anchor} at $t_0$ with $\epsilon=.01$, fixing the resulting $z_*$ throughout that piece. The function of $\xi$ given by
\[
 u(z_*,\xi z_*)-(g(t_0)-\varepsilon_X-Cb)\Rea z_*
\]
is nonnegative on the disc of radius $10b$ about $t_0+i\tau/z_*$ by \eqref{base} and Lipschitz continuity. In fact $|\tau/z_*|\ll X^{-124}$ and the real slope and shift are $s=\Rea(\xi z_*)/\Rea z_*=t_0+O(b)$ and $\im((\xi-s)z_*)=O(bS)$. The integral of the displayed function on the real interval is at most $Cb$ times its center value. For this last fact, factor the zeros inside a concentric disc of radius between $6b$ and $7b$ by Blaschke factors. Their number is bounded by a constant times the center value by Jensen at radius $9b$. Each Green function integrates to $O(b)$ by the logarithmic singularity, and Harnack bounds the harmonic remainder. Dividing by $S$, summing and using the Lipschitz bound proves \eqref{real} with $M_S$ equal on each interval to the excess in \eqref{real} divided by $S$ at its one chosen point $z_*$. Infinite values on null sets cause no issue.

In particular, for any subinterval $U\subset J'$,
\begin{equation}\label{localized}
 \int_U M_S\ll \int_{U+[-4X^{-40},4X^{-40}]}\Delta+O(X^{-40}).
\end{equation}
Here the partition lengths in the proof of \eqref{real} may be taken between $b/2$ and $b$. Sum the interval estimates over just those meeting $U$. This assertion concerns the same $M_S$ for every $U$.

\section{Interpolation by truncated multiplication}\label{sec:jet}
For related interpolation determinants see \cite{BN,BP}. We use a finite-dimensional multiplication operator to obtain an approximation common to all the zeros in a smaller bidisc.
\begin{lemma}\label{jet}
Let $B$ be holomorphic and bounded by one on a unit bidisc with $|B(0)|\ge e^{-D}$, $D\ge1$. Suppose $(m,n)$ are complex affine linear coordinates in this bidisc, with invertible linear part and moduli at most $C R$ throughout. For $R X^{-12}\le D\ll R$ the zeros in the concentric bidisc of radius $1/4$ with integer coordinates lie on the zero set of a nonzero real polynomial of degree $O(D L)$ in $(m,n)$.
\end{lemma}
\begin{proof}
Use the Hilbert space of polynomials of total degree at most $T$ with orthonormal monomials, dimension $P=(T+1)(T+2)/2$. Multiplication by $B$ followed by Taylor truncation to this space is a contraction by applying the Hardy norm inequality on smaller tori and taking limits. In degree order its determinant has modulus $|B(0)|^P$. Thus at most $DP/T$ singular values are smaller than $e^{-T}$. On the remaining left singular space each unit vector is the truncation of $Bf$ with $\|f\|_2\le e^T$. At a zero in the smaller bidisc its evaluation is bounded by
\[
 e^T\left(\sum_{k>T}(k+1)4^{-2k}\right)^{1/2}\le e^{-cT}
\]
for large $T$. Projecting the input polynomial onto the span of the left singular vectors for the small singular values therefore approximates evaluation at all these zeros with rank at most $DP/T$ and pointwise error $e^{-cT}$ on unit vectors. In particular, the approximation uses a single subspace for all rows of an evaluation matrix. This step requires no boundary free of zeros. The norm of evaluation on the full space is bounded uniformly there by $\big(\sum_{k\ge0}(k+1)4^{-2k}\big)^{1/2}$.

Use as columns $\binom m a\binom n b$ for $0\le a,b\le N$, where $N=\lceil A D L\rceil$ and $T=\lceil B_0 N L\rceil$. They have Hilbert norm at most $\exp(C_1 N L)$ by $k!\ge(k/e)^k$, the bound $R/N\le X^{12}$ and the torus supremum norm. The constant is independent of $A,B_0\ge1$. For example, each binomial of order $1\le k\le N$ is bounded by $(C'(R+N)/k)^k$, and $k\log(N/k)\le N/e$. The columns belong to the space since $T\ge 2N$. Set $M=(N+1)^2$. The rank ratio $DP/(TM)$ is $O(B_0/A)$. Choose $B_0$ large enough for the determinant estimate below and then $A$ large enough that this ratio is at most $1/2$. Expand any $M$-rowed square evaluation determinant by multilinearity in the columns. A term with more than $M/2$ approximating columns vanishes by rank. In the remaining terms the entrywise bounds above give the following bound for the full determinant,
\[
 M!\,2^M\exp\{M(C_2NL-cT/2)\}<1,
\]
since $\log M=O(N)$ and $T\ge B_0 NL$. The determinant is an integer. It therefore vanishes. The real evaluation matrix has a nonzero real null vector, also when it has fewer rows than columns. Our binomial polynomials are linearly independent, so this gives a nonzero polynomial of total degree at most $2N$.
\end{proof}

\section{Nonlinear factors at a translated integer scale}\label{sec:curve}
We use the partial Wronskians of Binyamini, Cluckers and Novikov \cite[arXiv, Section~3]{BCN}. It matters that the lattice is integral. The coordinate size used for the second interpolation will be $O(X^{15})$ even when $R$ is arbitrarily large.

\begin{lemma}\label{realcurve}
Off its real line factors, a real polynomial of degree $N\ge1$ in a box of side $O(R)$ contains at most
\[
 C\big[(N^2+NR/X^{15})L^9 + NR^{2/3}\big]
\]
integer points, for $R\ge X^{400}$.
\end{lemma}
\begin{proof}
Consider only the distinct nonlinear real irreducible factors. Put $k=\lceil A_0\log X\rceil$, with $A_0$ a sufficiently large absolute constant, and $m_0=(k+1)(k+2)/2$. A factor of degree $d$ with no regular real points contributes $O(d^2)$ by intersection with a polar. For the other factors partition into regular graph arcs with independent coordinate either horizontal or vertical and derivative bounded by one. This uses the singular points, the box boundary, and the conditions $P_x=\pm P_y$ for the factor $P$. The total number of cuts and arcs is $O(d^2)$ by B\'ezout. For the incidence count, a regular cut has at most two incident half-arcs. At a singular point of multiplicity $b$ there are at most $2b$ real half-branches and a generic polar has intersection multiplicity at least $b(b-1)$. A nonlinear factor with a real regular arc is absolutely irreducible, since otherwise the arc would lie in the intersection of distinct conjugate factors. On each regular piece the selected independent coordinate has nonvanishing tangent derivative, so the piece cannot be closed and is a single graph. Total length is $O(dR)$ by integrating the counts on horizontal and vertical lines.

For $2\le d\le k$ cut also at vanishing curvature. This adds $O(d^2)$ cuts by the implicit curvature equation $P_{xx}P_y^2-2P_{xy}P_xP_y+P_{yy}P_x^2=0$, which cannot hold on an entire nonlinear arc. Following the convex-arc argument of Jarn\'ik \cite{Ja}, on a strictly convex or concave graph, successive chords between lattice points have distinct directions. The sum of lengths of $b$ distinct nonzero integer vectors is $\gg b^{3/2}$ by counting vectors in a disc. Thus each arc of length $s$ contributes $O(1+s^{2/3})$. H\"older yields $O(d^2+d^{4/3}R^{2/3})$. For these small degrees we retain the factor $k^{1/3}$ in the sum below.

Suppose $d>k$. In the monomial basis of total degree at most $k$ form the initial Wronskians of orders $1,\ldots,m_0$ under the derivation $P_y\partial_x-P_x\partial_y$. The order-$b$ determinant has degree at most $b(k+bd)$. None vanishes identically on a regular arc, by analytic linear independence there (a polynomial of degree at most $k$ cannot contain the arc). Indeed independent analytic germs can be reduced to distinct leading orders, giving a nonzero leading Vandermonde determinant in the Wronskian. Changing to the graph parameter multiplies each Wronskian by a nonzero factor. Cutting at all their zeros costs $O(d^2 k^6)$ points by B\'ezout. On each resulting open arc every nonzero polynomial of degree $\le k$ has fewer than $m_0$ distinct zeros. This follows from P\'olya's criterion \cite{Po}. Divide by the first function, differentiate the remaining ratios and apply Rolle inductively. The new initial Wronskians are the next original ones divided by powers of the first function.

Cut further at zeros of graph derivatives through order $m_0+1$, omitting identically zero derivatives. Implicit differentiation gives numerators of degree $O(bd)$ at order $b$ over a power of the nonvanishing partial derivative, by induction. Hence these cuts cost $O(d^2 k^4)$. Finally split the independent-coordinate intervals into lengths at most $X^{15}$, adding $O(dR/X^{15})$ cuts. All positive-order derivatives through order $m_0$ now have constant weak sign and are monotone.

Consider one such graph $y=f(x)$ (after exchanging coordinates if necessary). Translate both coordinates by integers so their magnitudes are at most $H=C X^{15}$. Translation preserves the space of polynomials of degree $\le k$. Within distance one of the interval endpoints there are $O(1)$ integer abscissas. Partition the rest into $O(L)$ intervals of length at most $s$ and distance at least $s$ from the endpoints, by dyadic distance. On each,
\[
 |f^{(b)}|/b!\le H(C/s)^b,\qquad 1\le b\le m_0 .
\]
Indeed take the order-$b$ forward or backward difference with step $s/(2b)$ in the direction in which the absolute derivative increases. Its integral representation bounds $(s/(2b))^b |f^{(b)}|$ by $2^bH$. By the product rule, each translated monomial restricted to the graph has normalized derivatives of orders $b<m_0$ bounded by $(2H)^k(C'/s)^b$ (use the number of weak compositions of $b$).

Subdivide each interval into a fixed number of pieces of length $\le c s$. For $m_0$ integer points on one piece, replacing evaluation rows by successive divided differences and extracting the Vandermonde gives the integer determinant bound
\[
 m_0! (2H)^{km_0}(C'c)^{m_0(m_0-1)/2}.
\]
The logarithm is bounded by $O(k^2\log k+k^3L)+\binom{m_0}{2}\log(C^\prime c)$. Fix $C^\prime c<1$ and then choose $A_0$ large enough to make this negative. Vanishing would violate the preceding Wronskian criterion. Thus each graph piece before the dyadic subdivision contributes $O(L k^2)$ points. Summing the arc and cut bounds over factors proves the displayed estimate with $NR^{2/3}$ replaced by $k^{1/3}NR^{2/3}$. This last term is absorbed by $NR/X^{15}$ since $R\ge X^{400}$.
\end{proof}

\section{Mixed energy and choice of scales}\label{sec:energy}
Write $\nu=-g_Y''$, a positive measure of uniformly bounded mass on interior intervals. \par
\begin{lemma}[Mixed energy]\label{mixed}
For every nonnegative probability kernel $K$ of sufficiently small support, fixed for the sum over $j$, we have
\begin{equation}\label{energy}
 \sum_{j:R\ge X^{400}}\int_{J'}\Delta\,d(K*\nu)\ll L .
\end{equation}
\end{lemma}
\begin{proof}
Each summand uses its own $R$. Split the windows $[r,Y]$ into $O(L)$ chains of disjoint ordered windows by taking residue classes of $j$ modulo $301\log_2 X+1$. Include the gaps as extra intervals in each chain. Let $f_i$ be the envelopes at the resulting increasing radii, $\mu_i=-f_i''$ and $\delta_i=f_i-f_{i+1}\ge0$.

We prove the estimate first for a single translation. Take a smooth nonnegative cutoff $\chi$ equal to one on $J'$ and compactly supported in the interior of $J$. For $|a|$ smaller than the distance from its support to the boundary of $J$, put $f_i^a(t)=f_i(t-a)$, $\mu_i^a=-(f_i^a)''$ and $\delta_i^a=f_i^a-f_{i+1}^a$. Set
\[
 B_i(a)=\int\chi f_i'(f_i^a)'.
\]
All integrals here are in the slope variable. Integration by parts gives
\begin{align*}
 \int\chi\delta_i\,d\mu_{i+1}^a+\int\chi\delta_i^a\,d\mu_i
 &= B_i(a)-B_{i+1}(a)\\
 &\quad+\int\chi'\big(\delta_i(f_{i+1}^a)'+\delta_i^a f_i'\big).
\end{align*}
Indeed the cross terms in $\delta_i'(f_{i+1}^a)'+(\delta_i^a)'f_i'$ cancel. Integration by parts is valid for the continuous Lipschitz test factors against derivatives of functions of bounded variation, including their atoms.

Both terms on the left are nonnegative. The $B_i(a)$ are uniformly bounded, and the sum of the absolute errors is bounded by
\[
 C\int|\chi'|\sum_i(\delta_i+\delta_i^a)\ll1
\]
by pointwise telescoping. Sum over a finite chain, keep only the first term on the original windows and pass to the limit by nonnegativity. This bounds $\sum_j\int_{J'}\Delta\,d\nu^a$ by $O(L)$, uniformly in the fixed translation. Averaging in $a$ against $K$ proves \eqref{energy}.
\end{proof}

\paragraph{Assignment of blocks.} Assign each sufficiently late $j$ the largest dyadic $X$ for which $R\ge X^{400}$ and the block is good. Each fixed dyadic $X$ fails for only finitely many $j$, so ignoring bounded $X$ loses only finitely many blocks. The number assigned to any $X$ is $O(XL)$, by failure at $2X$ or the size cutoff, which alone accounts for at most $400$ indices since $X^{400}\le 2^j<(2X)^{400}$. We sum first over these blocks and then over dyadic $X$. Integrals involving $\Delta,\nu$ refer to the assigned window throughout the angular subdivision, including at all its ancestors.

\paragraph{Angular stopping.}
Follow the dyadic tree of cells meeting $I$, keeping only children meeting $I$ and starting at length $h_0$ between $\frac12 X^{-1/4}$ and $X^{-1/4}$, down to $h_*=X^{-8}$. Use a fixed half-open convention for samples. For a cell $C$ of length $h$ let $C^+$ denote the concentric interval of radius $10^5 h$. Stop at the first cell for which
\[
 \int_{C^+}\Delta> h^{9/4}.
\]
Otherwise bisect until $h_*$ and keep any still unstopped bottom cells separately. Initial cells pass since $h_0^{9/4}\gg X^{-9/16}>X^{-1}$ eventually. A first failure at $h_*$ counts as a stop. For a stopped cell, its parent passed, so $\int_{C^+}\Delta\ll h^{9/4}$. The same upper bound holds on unstopped bottom cells. Cells meeting an endpoint of $I$ are used at their full length, without clipping them to $I$. By bounded overlap at fixed $h$,
\begin{equation}\label{cellcost}
 \sum_{j\ {\rm assigned}\ X}\ \sum_{C\ {\rm stopped},\, |C|=h} h^{9/4}\ll L .
\end{equation}

Let $C^\sharp$ denote the concentric interval of radius $10^4h$. A cell is called high if $\nu(C^\sharp)>h^{1/4}$ and low otherwise. For each fixed $X,h$, before restricting the sum to assigned blocks and stopped cells, use in \eqref{energy} the uniform kernel of radius $2\cdot10^5h$. On $C^+$ its convolution has density at least $c\nu(C^\sharp)/h$. The kernel is the same for every $j$ at this width. Multiplying the two lower bounds gives $h^{9/4}h^{1/4}/h=h^{3/2}$ up to a constant. By bounded overlap at this one width,
\begin{equation}\label{highcost}
 \sum_{j\ {\rm assigned}\ X}\ \sum_{C\ {\rm stopped,\ high},\, |C|=h} h^{3/2}\ll L .
\end{equation}
The constant is uniform in $h$, since all these enlargements lie inside the fixed margins for large $X$.

Let $C$ be terminal, either stopped or passing at the bottom. For $t_0\in C$, $d\ge h$ and an interval $U\subset J'\cap[t_0-1000d,t_0+1000d]$, the passing ancestors give
\begin{equation}\label{ancestor}
 \int_U M_S(t)\,dt\ll \min(d^{9/4},X^{-1})\qquad(RX^{-26}\le S\le R).
\end{equation}
For $d\le h_0/2$ use a passing ancestor of width between $2d$ and $4d$ (or the top cell) and \eqref{localized}. The error $X^{-40}$ is negligible even at $h_*$. For larger $d$ use the global bound since $d^{9/4}\gg X^{-9/16}\gg X^{-1}$. Fixed multiples of the radius constant in this assertion can also be handled by increasing the ancestor width.

\section{Reduction to lines with many lattice points}\label{sec:cells}
In each terminal cell choose $t_i$ with $\Delta(t_i)\ll h^{5/4}$ by averaging. Set
\[
 m_i=h^{5/4}+h\nu(C^\sharp).
\]
Thus $m_i\ll h^{5/4}$ on low cells and $m_i\ll h$ on high cells. The supporting affine function $P_i$ from above to $g$ at $t_i$ satisfies
\[
 0\le P_i(t)-g(t)\le 2\cdot10^4h\nu(C^\sharp),\qquad t\in C^\sharp ,
\]
by integrating the one-sided derivatives. More explicitly, every intervening slope of the graph differs from the chosen supporting slope by at most $\nu(C^\sharp)$, including a possible jump at $t_i$. We can use any contact point in $C$ here.

Partition $[1,2]$ into a fixed number of intervals of radius $\le .02$ centered at $x$, assigning shared endpoints once for all. Use \eqref{anchor} at $S=R$, $\epsilon=.01$. In coordinates $z-z_*$ and $w-t_i z-i\tau$ take radii $.2R$ and $20hR$. A sample with $m/R$ in this interval and $n/m\in C$ has offsets at most $.03R$ and $2hR+r$ respectively, so it lies in the quarter bidisc. Throughout the bidisc $\Rea z\ge .79R$, $|s-t_i|\le20h/.79$ for $s=\Rea w/\Rea z$, and $|\im(w-sz)|\ll hR+r$. Thus $s\in C^\sharp$ and \eqref{base} applies. Thus
\[
 u(z,w)-(\Rea z)\big(P_i(\Rea w/\Rea z)-\varepsilon_X-2\cdot10^4h\nu(C^\sharp)\big)
\]
is nonnegative and at most $C R m_i$ at the center. Since the subtracted expression is real linear, the display is the negative log modulus of a holomorphic function with the same zeros. As $m_i\ge X^{-10}$, Lemma \ref{jet} applies with $D$ a constant times $Rm_i$ and gives a polynomial of degree $N_i\ll Rm_i L$ for each rectangle.

On unstopped bottom cells simply count $O(N_i R)$ points by vertical slicing, since there are at most $N_i$ vertical line factors and every other vertical slice contains at most $N_i$ points. Their total normalized cost per block is
\[
 O\big(L(h_*^{1/4}+h_*)\big)=O(LX^{-2})
\]
by bounded overlap and the curvature mass bound. This is summable since there are $O(XL)$ blocks at dyadic $X$.

On stopped cells Lemma \ref{realcurve} bounds the normalized count off the line factors by $O(L^{11}m_i^2)$ per rectangle, since $m_i\ge X^{-10}$. Assign each remaining sample to one line factor. A group consists of the points assigned to one such line in one rectangle. Normalize its population by dividing by $R$, reserving the divisor $R^2$ for its contribution to $d_j$. Discard only groups with population less than $R\rho_i$, including short vertical groups, where
\[
 \rho_i=\begin{cases} h^{17/16}&\text{low},\\ h^{7/8}&\text{high}.\end{cases}
\]
The normalized cost of these short groups is $O(Lm_i\rho_i)$. Together with the nonlinear cost this is at most
\[
 C L^{11}
 \begin{cases}
 h^{9/4}h^{1/16}&\text{low},\\
 h^{3/2}h^{3/8}&\text{high}.
 \end{cases}
\]
Thus \eqref{cellcost} and \eqref{highcost}, summed geometrically over $h\le X^{-1/4}$ and then over dyadic $X$, bound the total contribution of these groups and nonlinear factors. Explicitly, summing the two savings over dyadic widths gives $O(L^{12} X^{-1/64})$ for the cost over all assigned blocks at $X$, and $\sum_{X\ \mathrm{dyadic}} L^{12} X^{-1/64}<\infty$. This is where the logarithms from interpolation are absorbed.

\section{From surviving lines to deep radial values}\label{sec:lines}
All counts below are of assigned points. Write $S$ for a dyadic scale with $RX^{-26}\le S\le R$. A hit on a line is an intersection $(x,tx)$ with $.9S\le x\le 2.1S$, $t\in J'$, such that
\begin{equation}\label{deep}
 u(x,tx)-(g(t)-\varepsilon_X)x\ge c D_0 S,\qquad M_S(t)\le c_0 D_0/L .
\end{equation}
Here $D_0\ge c X^{-9}$ is a depth parameter attached to a group or a subinterval, $c>0$ is fixed, and $c_0$ is a sufficiently small fixed constant chosen after $c$. \par
\begin{lemma}[Transport to real slopes]\label{transport}
After removing groups of total contribution $O(X^9/R+X^{-6})$ to $d_j$, one can assign each distinct surviving line one scale $S$ and, on this line, disjoint measurable sets of hit slopes of total length at least a fixed constant times the number of its surviving points divided by $R$. Constants in this assertion may be small, but are independent of $X,j$.
\end{lemma}
\begin{proof}
We will repeatedly use the following elementary consequence of Blaschke division. If $V=-\log|B|\ge0$ on a disc with $B$ holomorphic, then in unit disc coordinates
\[
 V(v)\ge\sum_{w\in W}-\log\left|\frac{v-w}{1-\bar wv}\right|
\]
for any finite selection $W$ of zeros counted up to multiplicity. This follows by dividing by their finite Blaschke product and applying the maximum principle on circles tending to the boundary. On a fixed smaller concentric disc each selected zero in that disc contributes at least a positive constant. The inequality also holds for an identically zero restriction.

For later use, \eqref{ancestor} and Markov's inequality show that for any interval in that estimate the length lost by imposing $M_S(t)\le c_0 D_0/L$ is at most
\begin{equation}\label{bad}
 C L\min(d^{9/4},X^{-1})/D_0.
\end{equation}
This is uniformly $o(d)$ when $D_0\gg d$, since $\min(d^{1/4},X^{-1}/d^2)\le X^{-1/9}$. It is also $o(h)$ when $d=h$, $D_0\ge c h^{17/16}$, since the relative cost is $O(L h^{3/16})$.

\paragraph{Vertical lines.}
A retained group at $m$ has normalized population $\mu\ge\rho_i$, and $\mu\ll h$. It must be low for large $X$. On the disc $|w-mt_i|<8mh$ normalize by the supporting affine function as in the local polynomial argument. The $\mu R$ zeros in the quarter disc imply by Blaschke division a lower bound $c\mu R$ for the normalized negative logarithm in the quarter disc. This uses the fact that pseudohyperbolic distances within the quarter disc are bounded away from one. Returning to $u(m,mt)-(g(t)-\varepsilon_X)m$ costs $O(R h^{5/4})=o(\mu R)$ on $C$. This yields hits throughout $C$ except for $o(h)$ length by \eqref{bad}, with $D_0=\mu$, $S=R$. The cells for the same row are disjoint, taking a unique radial partition interval for that row.

\paragraph{Nonvertical lines.}
Write $n=am+b$, $a=p/q$ reduced with $q>0$, $\theta=|b|/R$. Each original group has normalized population at least $\rho_i\ge X^{-9}$, so $q\le 2X^9$ by integer spacing, and $b\in q^{-1}\mathbb Z$. In fact a group of $k\ge RX^{-9}$ distinct lattice points has extreme points differing by an integer multiple of $(q,p)$ of absolute multiplier at least $k-1$. The coordinate spans are $O_I(R)$, whence
\[
 q+|p|\ll_I X^9.
\]
This controls the numerator separately, which will be useful for packing. Discard $\theta<X^{-24}$. For such lines $a$ is bounded independently of $X$. At denominator $q$ there are $O(q)$ slopes, $O(1+qRX^{-24})$ intercepts per slope and $O(R/q)$ points per line. The normalized sum, counting each possible line once regardless of its number of groups, is $O(X^9/R+X^{-6})$ per block, summable over $X,j$.

Merge occurrences of each remaining line, retaining the original groups. Write $\sigma$ for its total normalized population, $H$ for the maximum cell width of its groups, and $t_*$ for the slope of a sample from a group of width $H$. Thus $\sigma\ge H^{17/16}$, and $\sigma\ge H^{7/8}$ if that chosen cell is high. On normalized rows $y=m/R$ the slope is $a+b/(Ry)$. Its derivative in modulus is between $\theta/4$ and $\theta$ on $[1,2]$. A group from a cell of width $h$ therefore has diameter at most $4h/\theta$ in $y$.

Fix a large constant $K$, depending on the fixed margins and the uniform Lipschitz bound for the envelopes. We make it large enough that all errors $O(\sigma/K)$ or $O(\mu/K)$ specified below are smaller than half the corresponding Blaschke saving. The constants in those errors are independent of $K$. All sufficiently small fixed enlargements of $I$ used below lie inside $J'$.

\paragraph{Case 1. Inward propagation}
Suppose $\sigma\ge K\theta$.
Set $d=\max(H,\sigma/K)$ and take dyadic $S$ with $d\le |b|/S<2d$. Start at $R$ and halve until $|b|/S\ge d$. This is possible with $RX^{-26}\le S\le R$, since $\theta\le d$, $\theta\ge X^{-24}$ and $\sigma\le 2$. On $|z-2R|<2R-S/4$ we have $\Rea z>S/4$ and
\[
 s=\Rea(az+b)/\Rea z=a+b/\Rea z,\qquad |s-a|\le8d.
\]
Thus $s$ lies in $J'$, since $|a-t_*|\le\theta$. The imaginary shift in \eqref{base} is bounded by $8d|\im z|$. At $x\in[S,2S]$ each sample contributes at least $c_1 S/R$ to the negative log modulus after nonnegative normalization. Indeed in unit coordinates the sample has modulus at most $.6$ and $1-|v_x|^2\gg S/R$, where $v_x=(x-2R)/(2R-S/4)$. For a sample of unit coordinate $w_0$, $1-|\frac{v_x-w_0}{1-\overline{w_0}v_x}|^2=(1-|v_x|^2)(1-|w_0|^2)/|1-\overline{w_0}v_x|^2$, so the disc Blaschke formula gives the claim.

If $d=\sigma/K$, normalize on this disc by taking
\[
 u(z,az+b)-(g(a)-\varepsilon_X)\Rea z+C|b|
\]
which is nonnegative by \eqref{base} and Lipschitz continuity. At $x$ the saving $c_1\sigma S$ loses at most $O(|b|)=O(\sigma S/K)$ in returning to the baseline at $t=a+b/x$. If $d=H>\sigma/K$ the cell at $t_*$ must be low for large $X$. Use its supporting affine function at $t_*$ instead of the constant $g(a)$, subtracting also the curvature error from the affine lower bound as in the cell estimate. The slope stays within $9H$ of $t_*$, and the subtracted expression is real affine in $z$. At $x$ this costs only $O(S H^{5/4})=o(\sigma S)$.

For clarity, if $P(s)=A+Bs$ is the supporting line and $E=2\cdot10^4 H\nu(C^\sharp)$, the normalized negative log on the line is
\[
 u(z,az+b)-(A+Ba-\varepsilon_X-E)\Rea z-Bb.
\]
At a real point $x$ the difference from the desired excess is $x(E+g(t)-P(t))\in[0,xE]$. The other uses of affine normalization on a line have the same formula with the appropriate cell width.

The image of $[S,2S]$ in slopes has length $|b|/(2S)\ge d/2$, lies within $3d$ of $t_*$, and gives \eqref{deep} with $D_0=\sigma$ except for $o(d)$ length by \eqref{bad}. If $d=H$ use $\sigma\ge H^{17/16}$, otherwise $\sigma=Kd$. This pays for the population since $d\ge\sigma/K$.

\paragraph{Case 2. Small offset}
Suppose $\sigma<K\theta$ and $\theta\le 100H$.
Now $\sigma\le100K H$ so the cell at $t_*$ is low. Use $S=R$ and the disc $|z-1.5R|<1.2R$. All samples and $[R,2R]$ lie in a fixed smaller concentric disc. Throughout, $|s-t_*|\le 5\theta\le500 H$ and $|\im((a-s)z)|\le4\theta R$, so the same affine normalization costs $O(RH^{5/4})=o(\sigma R)$. Blaschke division thus supplies depth $D_0=\sigma$ on the slope image of $[R,2R]$, of length $\theta/2>\sigma/(2K)$. Here \eqref{bad} with $d=H$ costs $O(L H^{9/4}/\sigma)$. This is $o(\sigma)$ since $\sigma^2\ge H^{17/8}$ and $L H^{1/8}=o(1)$.

\paragraph{Case 3. Local stopping}
Suppose $\sigma<K\theta$ and $\theta>100H$.
Take $S=R$. Center a starting interval at one row $y_0$ of each group of width $h$, with radius $v_0=4h/\theta<.04$. It contains that group. Mass means the number of assigned rows of the merged line divided by $R$. Among dyadic enlargements $v=2^k v_0$, $k\ge0$, take the largest satisfying
\[
 \mu(v):=\text{mass in }[y_0-v,y_0+v]\ \ge K_1\theta v ,
\]
where $K_1>100K$ is a sufficiently large fixed constant. Test all enlargements with $K_1\theta v\le\sigma$, since failure need not persist at the next radius. If none qualifies, keep $v=v_0$. Successful radii satisfy $v<1/100$ by the case assumption. In both situations $\mu(4v)<4K_1\theta v$. Select disjoint intervals greedily by decreasing radius. Every omitted interval meets one selected interval of at least its radius and is contained in its triple. Thus these triples cover all original groups, so
\[
 \sum_{\rm selected}\theta v\ge \sigma/(4K_1).
\]
The selected intervals are contained in $[.96,2.04]$, where $|dt/dy|=\theta/y^2$ and $t$ is strictly monotone. Their images in slopes are disjoint and have lengths comparable to $d=\theta v\ge4h$.

Write $t_0=a+b/(Ry_0)$ and $\mu=\mu(v)$. On $|z-Ry_0|<4vR$ we have $\Rea z/R\ge .84$, hence $|s-t_0|\le 4\theta v/.84$ and $|(a-s)\im z|\le4\theta vR/.84$. For a successful radius $d\le\mu/K_1$ so slopes and shifts are admissible. Normalize by the constant slope value $g(t_0)$, with error bounded by $C d R$ from Lipschitz continuity. The zeros in the closed quarter disc give a saving $c_2\mu R$ there and the error is absorbed by choosing $K_1$ large. If no enlargement including the initial interval succeeds, then $d=4h$. Its group must be low since otherwise $\mu\ge h^{7/8}>4K_1 h$ for large $X$. Use the supporting affine function at $t_0$ with error $O(Rh^{5/4})=o(\mu R)$. Thus each image supplies depth $D_0=\mu$. The loss from \eqref{bad} is $o(d)$ in the successful case. In the failed case it is $O(L h^{9/4}/\mu)=o(h)$ since $\mu\ge h^{17/16}$. The length estimates concern the measurable sets left after the second test in \eqref{deep}. On each line, even if the depths differ, the chosen measurable sets are disjoint up to endpoints. Choosing the smallest of the fixed depth gains in the cases above gives a single $c$ in \eqref{deep}. For any fixed $c_0>0$ the discarded fractions tend to zero uniformly, so we may take $c_0$ as small as needed below.
\end{proof}

\section{Charging distinct hits to actual radial zeros}\label{sec:pay}
For each dyadic $S\ge1$ define
\[
 Z_S(t)=\#\{y:|y-1.5|\le1.2,\ F(Sy,tSy)=0\},
 \qquad \gamma_S=S^{-1}\int_{J'} Z_S(t)\,dt .
\]
Use multiplicity and ignore identically zero slices on a null set. The latter are among the finitely many zeros of $t\mapsto F(x_0,tx_0)$ on $J'$. The counts are measurable by decreasing open-disc enlargements, for which the counts are lower semicontinuous on the nonidentically zero slices by Rouch\'e's theorem. We have
\begin{equation}\label{radialsum}
 \sum_{S\ge1,\ S\ {\rm dyadic}}\gamma_S<\infty .
\end{equation}
For almost every $t$, map the right half-plane to the disc taking $x_0$ to zero. Jensen's formula for the bounded radial restriction and $1-a^2\le-2\log a$ for $0<a\le1$ give
\[
 \sum_{\zeta:F(\zeta,t\zeta)=0}
 \left(1-\left|\frac{\zeta-x_0}{\zeta+x_0}\right|^2\right)
 \le 2u(x_0,tx_0).
\]
Now $1-|(\zeta-x_0)/(\zeta+x_0)|^2=4x_0\Rea\zeta/|\zeta+x_0|^2\gg 1/S$ for $\zeta=Sy$ in the indicated disc. The dilated discs have bounded overlap since $.3S\le|\zeta|\le2.7S$ and $-\log|F(x_0,tx_0)|$ is integrable on $J'$ by isolated zeros.

Fix the original block $R$ and one of its scales $S$. Use Lemma~\ref{transport} and count the retained hits at slope $t$ by $P_S(t)$. There is at most one per line. Unlike $Z_S$, the function $P_S$ depends also on $R,X$. For $y=x/S$ in a subinterval of $[.9,2.1]$ of length $\ell$ we have the packing bound
\begin{equation}\label{packing}
 \#\text{hits in the subinterval}\ll X^{18}+X^{27}R\ell.
\end{equation}
Write every line as $qn-pm=c'$ with coprime $p,q$, $q>0$ and $c'=qb\in\mathbb Z\setminus\{0\}$, using $(p,q)=(-1,0)$ and $c'=m$ for vertical lines. There are $O(X^{18})$ choices of $(p,q)$ by the separate numerator and denominator bounds. For a fixed pair the integer
\[
 c'=S(qt-p)y
\]
ranges over an interval of length $O(R X^9 \ell)$. Each triple specifies at most one hit. This proves \eqref{packing}, even counting coincidences.

For distinct triples with constants $c_i,c_j$, write $A_i(t)=q_i t-p_i$ and likewise $A_j$. At simultaneous hits both denominators are nonzero and
\[
 y_i-y_j=\frac{c_i A_j(t)-c_j A_i(t)}{S A_i(t) A_j(t)}.
\]
The numerator is an integer affine polynomial, nonzero as a polynomial by primitivity, sign convention and nonzero constants. For each nonconstant numerator exclude the interval of radius $R^{-8}$ about its root. Each retained line has an assigned point, so there are $O(R^2)$ lines. Even taking all pairs costs $O(R^{-4})$ in length. Off these intervals the numerator has absolute value at least $R^{-8}$, also for constant numerators. The denominator is $O(R X^{18})$, hence the separation exceeds $R^{-14}$. This argument covers parallel and vertical lines as well. The loss is negligible for each entire line, whose retained length is $\gg X^{-9}$.

\begin{lemma}[Simultaneous counting]\label{simul}
For sufficiently small fixed $c_0$ in \eqref{deep}, outside the exceptional set just constructed and the null set of identically vanishing slices,
\begin{equation}\label{pay}
 P_S(t)\le Z_S(t)+O(R X^{-30}).
\end{equation}
\end{lemma}
\begin{proof}
If there are hits let $D$ be the minimum of their depths $D_0$, so $D\ge c X^{-9}$ and $M=M_S(t)\le c_0 D/L$. This uses a single $M_S(t)$ for all the lines and allows different depths. On the disc of radius $1.3$ about $y_*=z_*/S$ from \eqref{real} the function
\[
 V(y)=u(Sy,tSy)-(g(t)-\varepsilon_X)S\Rea y
\]
is the negative logarithm of the modulus of a holomorphic function bounded by one, with $0\le V(y_*)\le SM$. Indeed $|y_*-1.5|\le .01$ and all hits are within $.61$ of $y_*$. Jensen gives at most $C SM$ zeros in radius $1.1$. Factor out zeros in a disc of radius between $1$ and $1.1$ with zero-free boundary by disc Blaschke factors. All these zeros count toward $Z_S(t)$. The nonnegative harmonic remainder is at most $CSM$ on the hit interval by Harnack, and each Green term is bounded above by $\log(3/|y-\zeta|)$.

Delete one nearest hit for each factored zero, taking the union of the deletions. Even in a tie choose just one, charging at most $Z_S(t)$ hits in total. By the triangle inequality each surviving hit is at distance at least $R^{-14}/2$ from every such zero. Fix one zero $\zeta$ and let $N(s)$ count surviving hits within distance $s$ of it. Set $\delta=X^{-100}$ and $\eta=R^{-14}/2$. Since the real intersection of a disc of radius $s$ has length at most $2s$, \eqref{packing} gives $N(s)\ll X^{18}+X^{27}Rs$. The sum of the Green terms at distances less than $\delta$ is bounded by
\begin{align*}
 N(\delta)\log(3/\delta)+\int_\eta^\delta N(s)\,\frac{ds}{s}
 &\ll X^{18}(L+\log R)+X^{27}R\delta(L+1)\\ 
 &\ll RX^{-50}.
\end{align*}
Here $(\log R)/R\ll L X^{-400}$ uniformly for $R\ge X^{400}$. Each remaining term at distance at least $\delta$ is $O(L)$. Thus, for $P'$ surviving hits, summing the depth lower bound against the harmonic remainder and at most $CSM$ Green functions gives
\[
 c D S P'\le C S M(LP'+R X^{-50}).
\]
Take $c_0$ sufficiently small and absorb the first term. Then $P'\ll (M/D)RX^{-50}\ll RX^{-50}/L$. This proves \eqref{pay}. 
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{result}]
The removed hits in Lemma~\ref{simul} cost at most $Z_S(t)$, independent of the block. We keep this count even when Jensen's upper bound $CSM$ is much larger.

Each line has retained slope length $\gg$ its normalized population. This remains true off the common exceptional set. The retained population divided by $R^2$ is therefore at most $C/R$ times the sum of the integrals of the hit counts off that set. Thus integrating and summing \eqref{pay} shows that the contribution to $d_j$ of all the retained groups is at most
\[
 C\sum_{RX^{-26}\le S\le R,\ S\ {\rm dyadic}}\frac SR\,\gamma_S
 + O(L X^{-30}).
\]
The errors sum over the $O(X L)$ blocks assigned to each dyadic $X$. For the main term sum over all dyadic $R$ first at fixed $S$. Each $R$ has only one assigned $X$. Since $\sum_{R\ge S,\ R\ {\rm dyadic}} S/R=2$ this costs at most $2C\sum_S\gamma_S$.  This is finite by \eqref{radialsum}. Collecting the bounds for the bottom cells, the stopped cells, the small intercepts and the simultaneous counting error, respectively, leaves at most a constant times
\[
 \sum_{X\ {\rm dyadic}}
 \left(L^2X^{-1}+L^{12}X^{-1/64}
 +XL(X^{-391}+X^{-6})+L^2 X^{-29}\right)
\]
over sufficiently large $X$. Each series converges.
\end{proof}

\section{Margins and sharpness}

A borderline case for the stopping rule is a low cell whose long line has population just above its threshold, with slope image comparable to the population divided by $R$. The relevant excluded fraction in Case 2 is bounded by $CLH^{9/4-2(17/16)}=CLH^{1/8}$. The low-cell short-line saving independently requires $5/4+17/16>9/4$. Thus both inequalities are strict. Treating every vertical factor as a discard would instead give $5/4+1=9/4$, explaining the vertical-line argument.

The exponent one in Theorem~\ref{result} is sharp. Take $F$ to be a Blaschke product in the first variable only. Given $0\le a_j\le1$ with $\sum a_j<\infty$, place its zeros at $\lfloor 2^j a_j\rfloor$ distinct integer rows per block. The half-plane Blaschke condition holds. In a sector of positive width these rows give $d_j\asymp 2^{-j}\lfloor 2^j a_j\rfloor$ for large $j$, when all lattice zeros are counted. Taking $a_j=c/(j\log^2(j+1))$ with $c>0$ small gives a single example for which $\sum d_j^p=\infty$ for every $0<p<1$.

\paragraph{Higher dimensions.}
For positive integer triples in a fixed cone where $m,n,p$ are pairwise comparable, the corresponding question asks whether $\sum 1/(mnp)=\infty$ implies completeness in $L^2([0,1]^3)$ and uniform density among continuous functions on the cube vanishing where $xyz=0$. This is the cone analogue of the counting condition in \cite{Kr} with dimension three. The present argument uses planar curves in Lemma~\ref{realcurve} and estimates for concave functions of one slope variable in Sections~\ref{sec:energy}--\ref{sec:cells}. In dimension three one would have to control algebraic surfaces and a two-dimensional family of slopes. We make no general higher-dimensional claim.

\paragraph{Use of artificial intelligence.}
OpenAI's ChatGPT was used extensively in the development of the argument, preparation of the text, literature searches and proof checks. The mathematical argument is given in full above and does not depend on numerical experiments.


\begin{thebibliography}{99}
\small\raggedright

\bibitem{Be} B. Berndtsson, Zeros of analytic functions of several variables, \href{https://doi.org/10.1007/BF02385999}{Ark. Mat. 16 (1978), 251--262}.
\bibitem{Be2} B. Berndtsson, \href{https://arxiv.org/abs/2210.00530}{Plurisubharmonic functions and real submanifolds of $\mathbb C^n$}, \href{https://doi.org/10.1016/j.indag.2023.01.004}{Indag. Math. 34 (2023), 357--366}.
\bibitem{BCN} G. Binyamini, R. Cluckers and D. Novikov, \href{https://arxiv.org/abs/2302.04209v2}{Bounds for rational points on algebraic curves, optimal in the degree, and dimension growth}, \href{https://doi.org/10.1093/imrn/rnae034}{Int. Math. Res. Not. IMRN 2024, no.~11, 9256--9265}, especially Section~3.
\bibitem{BN} G. Binyamini and D. Novikov, \href{https://arxiv.org/abs/1605.04537}{The Pila--Wilkie theorem for subanalytic families: a complex analytic approach}, \href{https://doi.org/10.1112/s0010437x17007333}{Compos. Math. 153 (2017), 2171--2194}.
\bibitem{Bl} T. Bloom, \href{https://doi.org/10.1090/S0002-9947-1990-0984854-4}{A spanning set for $C(I^n)$}, Trans. Amer. Math. Soc. 321 (1990), 741--759.
\bibitem{BP} E. Bombieri and J. Pila, The number of integral points on arcs and ovals, \href{https://doi.org/10.1215/S0012-7094-89-05915-2}{Duke Math. J. 59 (1989), 337--357}.
\bibitem{HL} W. K. Hayman and E. F. Lingham, \emph{Research Problems in Function Theory}, \href{https://doi.org/10.1007/978-3-030-25165-9}{Fiftieth Anniversary Edition, Springer, 2019}. See Problem~7.19 in \href{https://arxiv.org/abs/1809.07200v2}{arXiv:1809.07200v2}.
\bibitem{He} S. Hellerstein, \href{https://doi.org/10.1090/S0002-9947-1971-0285724-8}{Some analytic varieties in the polydisc and the M\"untz--Szasz problem in several variables}, Trans. Amer. Math. Soc. 158 (1971), 285--292.
\bibitem{Ja} V. Jarn\'ik, \"Uber die Gitterpunkte auf konvexen Kurven, \href{https://doi.org/10.1007/BF01216795}{Math. Z. 24 (1926), 500--518}.
\bibitem{KH} J. Korevaar and S. Hellerstein, \href{https://doi.org/10.1090/pspum/011/0235150}{Discrete sets of uniqueness for bounded holomorphic functions $f(z,w)$}, Proc. Sympos. Pure Math. 11 (1968), 273--284.
\bibitem{Ko} J. Korevaar, M\"untz-type theorems for arcs and for $\mathbb R^n$, Second Edmonton Conference on Approximation Theory (Edmonton, 1982), CMS Conf. Proc. 3 (1983), 199--225.
\bibitem{Kr} A. Kro\'o, \href{https://doi.org/10.1090/S0002-9939-1994-1181170-4}{A geometric approach to the multivariate M\"untz problem}, Proc. Amer. Math. Soc. 121 (1994), 199--208.
\bibitem{Po} G. P\'olya, On the mean-value theorem corresponding to a given linear homogeneous differential equation, \href{https://doi.org/10.2307/1988819}{Trans. Amer. Math. Soc. 24 (1922), 312--324}.
\bibitem{Ro} L. I. Ronkin, \href{https://doi.org/10.1007/BF01075648}{Some questions of completeness and uniqueness for functions of several variables}, Funct. Anal. Appl. 7 (1973), 37--45.
\bibitem{Vi} A. Vidras, \href{https://doi.org/10.1080/17476939908815209}{Local residues and discrete sets of uniqueness}, Complex Variables Theory Appl. 40 (1999), 63--92.
\end{thebibliography}
\end{document}